\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\D}{\mathcal D}

\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\diag}{diag}
\allowdisplaybreaks
\title[Optimal estimation with sparse gross errors]{Optimal Gaussian error exponents for heterogeneous sensors with known and unknown covariance}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal Gaussian error exponents for heterogeneous sensors with known and unknown covariance}}
\begin{document}
\begin{abstract}
For repeated Gaussian measurements with up to $B$ persistently faulty channels, one estimator attains the optimal exponent at every threshold for arbitrary heterogeneous linear sensors with known covariance. With $b$ faults, consistency through $B$ costs $b+B$ erasures. For unknown covariance we characterize all simultaneous exponent requirements by a test on at most $q+1$ models for a target of rank $q$. At threshold $t$ times the true inverse gain after $b+B$ erasures, the minimax exponent over positive definite covariances for one contrast is $t^2/2$ up to $t=1$ and $1/2+\log t$ thereafter, provided a residual contrast survives every $2B$ erasures. One rule attains all these rates. For scalar channels at $b=B$, the boundary case $m-\rank A=2B$ instead gives the quadratic exponent throughout. We give finite-sample bounds, the transition for growing designs and the optimal moderate deviation rate for vector targets. We also characterize simultaneous deterministic error bounds for energy noise and give sharp radius criteria for separately bounded vector readings, including clock comparisons.
\end{abstract}
\maketitle
\enlargethispage{3pt}

\section{The exponent and the cost of adaptation}

A measuring instrument is calibrated by a matrix $A$. Several channels may fail throughout a sequence of repeated measurements. The same estimate may be used at many thresholds with the fault count unknown. How much does each uncertainty cost? With known covariance, one continuous rule attains the best decay rate at all thresholds and all fault counts. If the covariance has to be learned, an additional transition occurs even without faults.

Let $A:\R^n\to\R^m$ and $T:\R^n\to\R^p$ be linear, $T\ne0$. The quantity of interest is $Tx$. Partition the observation coordinates into $M$ channels of possibly unequal dimensions. Write $E_D$ for the coordinate subspace on the channels in $D$. Use the norm $|v|=\|\Sigma^{-1/2}v\|_2$ on observations for known $\Sigma>0$, and Euclidean norm $\|\cdot\|$ on targets. Set
\begin{equation}\label{gain}
 K_j=\max_{|D|\le j}\ \sup_{u}\ \frac{\|Tu\|}{\operatorname{dist}(Au,E_D)} .
\end{equation}
Here $|D|$ denotes cardinality, $0/0=0$, and a positive numerator over zero gives infinity. In the denominator one may use the norm of $(Au)_{D^c}$ with covariance $\Sigma_{D^c,D^c}$, by minimizing the full quadratic form over the free entries. Thus correlated noise requires the surviving covariance. Assume $K_{2B}<\infty$, or equivalently $\ker A_{D^c}\subseteq\ker T$ whenever $|D|\le 2B$.

At times $t=1,\ldots,N$ observe
\begin{equation}\label{rep}
 Y_t=Ax+e_t+f_t,\qquad e_t\ \text{independent } N(0,\Sigma),\qquad f_t\in E_D .
\end{equation}
The same set $D$ of at most $b$ channels covers the faults at all times. The $f_t$ may vary arbitrarily, even with the data. The bounds allow $D$ itself to be chosen from the data, provided it covers the whole record. Write $P_{N,b}(a)$ for the supremum, over states and such faults, of the probability of error strictly larger than $a$ for an estimator based on the first $N$ measurements. We call a sequence consistent through $B$ if $P_{N,B}(a)\to0$ for all $a>0$.

\begin{thm}[Simultaneous Gaussian exponents]\label{th:exp}
There is a single continuous function $g$ of the sample mean, independent of $N$, $a$ and $b$, for which
\begin{equation}\label{exponent}
 \lim_{N\to\infty}-\frac1N\log P_{N,b}(a)
   =\frac{a^2}{2K_{b+B}^2}\qquad (a>0,\ 0\le b\le B).
\end{equation}
For every sequence consistent through $B$, even randomized and using the full sample, the limsup is at most the right side. At $b=B$ this upper bound holds without consistency. The same conclusions hold at $a=a_N$ with $Na_N^2\to\infty$, dividing by $Na_N^2$ and replacing $a^2$ by one on the right, if consistency is imposed at every scale $\eta a_N$ for fixed $\eta>0$.
\end{thm}

For $T=I$ and independent scalar channels the exponent at $b=B$ is
\[
 \frac{a^2}2\min_{|D|\le 2B}
 \lambda_{\min}\big(A_{D^c}^{\mathsf T}\Sigma_{D^c,D^c}^{-1}A_{D^c}\big).
\]
Ren, Mo, Chen and Johansson \cite[Theorem 2]{R} obtained a threshold-dependent optimal estimator. Their Lemma 7 gives the upper bound above, and their Theorem 4 attains it simultaneously in the homogeneous scalar model. Their Section VI asks about heterogeneous sensors. Theorem~\ref{th:exp} answers this question. For a fixed bound $B$, the constant-gain extension principle underlying the answer is classical Kirszbraun theory \cite{K,ALM}. Adaptation across counts involves unequal gains.

\subsection{What changes when the covariance is unknown}
A natural unit of target error is $K_{b+B}(\Sigma)$, the inverse gain for the true covariance. For known covariance the exponent at $t$ such units is $t^2/2$. For an unrestricted unknown covariance and a scalar target, suppose every removal of $2B$ channels leaves at least one nonzero linear contrast with known zero mean. Theorem~\ref{th:transition} gives the following minimax exponent over all positive definite covariances, simultaneously for $0\le b\le B$:
\[
 \begin{cases}
 t^2/2 & 0<t\le1,\\
 1/2+\log t & t>1.
 \end{cases}
\]
The change comes from a random regression denominator. Its beta law gives a finite-sample minimax formula for every linear target without faults, and matching powers of $N$ with faults when the residual dimensions agree. For individual scalar channels Corollary~\ref{cor:classification} gives matching orders without any general position hypothesis. Corollary~\ref{cor:growing} treats dimensions comparable to the number of repetitions. Theorem~\ref{th:region} characterizes simultaneous absolute or normalized exponent requirements over arbitrary covariance families. For a scalar target it reduces to a one-dimensional maximization per pair of models. Theorem~\ref{th:free} decides when the full known-covariance rates can be retained without calibration. At moderate deviations every vector target recovers the known-covariance exponent with $b+B$ erasures by Theorem~\ref{th:moderate}.

\subsection{The deterministic basis of the known-covariance rule}
Consider a single observation
\begin{equation}\label{one}
                     y=Ax+f+e,\qquad f\in E_D,\quad |D|\le b .
\end{equation}
The scale of the ordinary measurement error $e$ may or may not be specified. In either case the statistician knows $B$.

\begin{thm}[Sharp simultaneous error profiles]\label{th:prof}
Let $0\le b,c\le B$ and let all requested bounds be nonnegative.
\begin{enumerate}
\item Given $\varepsilon>0$, a single estimator achieves
$\|\widehat u(y)-Tx\|\le r_b$ whenever $|e|\le\varepsilon$ in \eqref{one}, simultaneously for all $b$, if and only if
\begin{equation}\label{fixed}
                    r_b+r_c\ge2\varepsilon K_{b+c}\qquad\text{for all }b,c.
\end{equation}
\item A single estimator achieves $\|\widehat u(y)-Tx\|\le L_b |e|$ without knowing the scale, simultaneously for all $b$, if and only if
\begin{equation}\label{all}
                       L_b\ge K_{b+B}\qquad\text{for every }b.
\end{equation}
It may be chosen globally $K_{2B}$-Lipschitz.
\end{enumerate}
In particular the minimax error at known $b$ and $\varepsilon$ is $\varepsilon K_{2b}$. The smallest factors relative to this oracle, with the fault count unknown, are respectively
\begin{equation}\label{factors}
 \max_{b,c\le B}\frac{2K_{b+c}}{K_{2b}+K_{2c}}\le 2,
 \qquad
 \max_{b\le B}\frac{K_{b+B}}{K_{2b}}.
\end{equation}
The first bound is sharp and the second factor is unbounded even when $n=p=B=1$.
\end{thm}

Mo and Murray \cite[Theorems 2 and 4]{M} computed the worst feasible diameter for full-state estimation with ellipsoidal noise and gave a semidefinite center at given observations. Their radius bounds differ by a factor $\sqrt 2$. For positive definite noise shape Theorem~\ref{th:prof} attains the lower endpoint. The distinction between a single ellipsoidal constraint and individual sensor tolerances matters. In Section~\ref{sec:rows} we show that with separate tolerances a dimension factor really can occur.

\section{Intersecting the error balls}

We prove both profile criteria on a union of linear models. A basic identity for centers $u_i\in\R^p$, radii $r_i\ge0$, and probability weights $\alpha_i$ on a finite list is
\begin{equation}\label{variance}
 V_\alpha(u)=\sum_i\alpha_i\left\|u_i-\sum_j\alpha_j u_j\right\|^2
 =\tfrac12\sum_{i,j}\alpha_i\alpha_j\|u_i-u_j\|^2.
\end{equation}

\begin{lem}[Unequal balls]\label{lem:ball}
A collection of closed balls $(u_i,r_i)$ has a common point if and only if
$V_\alpha(u)\le\sum_i\alpha_i r_i^2$ for every finite subcollection and all probability weights. It suffices to test at most $p+1$ balls.
\end{lem}
\begin{proof}
Necessity follows by computing squared distances to a common point. For a finite family minimize $\max_i(\|z-u_i\|^2-r_i^2)$. The minimizer lies in the convex hull of the active centers, since otherwise strict separation gives a common descent direction. Write it as a convex combination of at most $p+1$ active centers. The objective there equals $V_\alpha(u)-\sum_i\alpha_i r_i^2$. Compactness of any one ball covers infinite families.
\end{proof}

Consider finitely many linear subspaces $H_i$ of a Euclidean observation space and linear maps $U_i:H_i\to\R^p$. Define
\[
       k_{ij}=\sup_{z\in H_i,\ w\in H_j}
                 \frac{\|U_i z-U_j w\|}{|z-w|},
\]
assumed finite. Call $(z,U_i z)$ an anchor of type $i$. For the model \eqref{one} take
\[
            H_D=\ran A+E_D,\qquad U_D(Ax+f)=Tx .
\]
These maps are well defined by the kernel condition, and $k_{DF}$ is the gain in \eqref{gain} for the particular erasure $D\cup F$. Indeed, differences of two arbitrary faults run over $E_{D\cup F}$. The maximum over $|D|\le b, |F|\le c$ is $K_{b+c}$ by partitioning the indices. For arbitrary profiles include a copy of $H_D$ for each budget $b\ge |D|$ up to $B$, using its corresponding radius or slope. If $K_{2B}=\infty$, identical noiseless reports can correspond to arbitrarily separated targets, by scaling a kernel vector.

\begin{proof}[Proof of Theorem~\ref{th:prof}]
For a common noise bound the pair of anchors $z,w$ can give the same observation at their midpoint after scaling them to have distance $2\varepsilon$. Thus $r_i+r_j\ge2\varepsilon k_{ij}$ is necessary, using model-specific radii and arbitrary scaling within the subspaces. For sufficiency take at a fixed $y$ all anchors $z_i$ with $|z_i-y|\le\varepsilon$ and demand balls centered at $U_i z_i$ of radii $r_i$. Indices in any finite list may repeat. Put $v_i=(z_i-y)/\varepsilon$ and append a separate orthogonal coordinate to each $v_i$ to make it a unit vector $w_i$. Distances can only increase. For any two entries,
\begin{align*}
 \|U_i z_i-U_j z_j\|^2
 &\le \frac{(r_i+r_j)^2}{4}|w_i-w_j|^2
 \le |r_iw_i-r_jw_j|^2 .
\end{align*}
The difference in the last inequality is $(r_i-r_j)^2|w_i+w_j|^2/4$. Apply \eqref{variance} and Lemma~\ref{lem:ball}. The required estimate exists at every $y$.

Without a scale bound, a noiseless observation $w\in H_j$ must be mapped to $U_jw$. Comparing it with an anchor in $H_i$ gives $L_i\ge k_{ij}$. Conversely suppose $k_{ij}\le\min(L_i,L_j)$. Take any $y$ and any finite anchor list, now with radii $L_i|z_i-y|$. By \eqref{variance},
\begin{align*}
 V_\alpha(U_i z_i)
 &\le\int_0^\infty \tfrac12\sum_{i,j\in I_t}\alpha_i\alpha_j|z_i-z_j|^2\,dt
 \le\int_0^\infty \sum_{i\in I_t}\alpha_i|z_i-y|^2\,dt\\
 &=\sum_i\alpha_i L_i^2|z_i-y|^2,\qquad I_t=\{i:L_i^2\ge t\}.
\end{align*}
The middle bound follows by normalizing the weights on $I_t$ and using their mass at most one. Lemma~\ref{lem:ball} again applies. To obtain a Lipschitz rule take the minimal slopes $L_i=\max_j k_{ij}$. Adjoin the new point and its chosen value as an anchor with slope $\max_i L_i$. The pairwise inequalities persist. Repeat on a countable dense set and extend by continuity. This proves both criteria, on substituting the fault models.

The oracle follows by taking just one budget. Substitution gives \eqref{factors}, using $K_{b+c}\le\max(K_{2b},K_{2c})$. For the sharpness claims measure one scalar with a single gain $H>1$ and $m-1$ unit gains, $m\ge3$, with identity covariance. Then
\[
 K_0=(H^2+m-1)^{-1/2},\qquad K_1=(m-1)^{-1/2},\qquad K_2=(m-2)^{-1/2}.
\]
Let $H\to\infty$ and then $m\to\infty$. The pair $(0,1)$ gives the first limit two, and even fixed $m$ gives unbounded $K_1/K_0$.
\end{proof}

\section{Gaussian inference and a finite-sample converse}

Let $\Phi$ be the standard normal distribution function. The next bound applies even if an estimator is tuned to a particular sample size and threshold.

\begin{lem}[Tradeoff between two error probabilities]\label{lem:test}
Suppose $P_{N,b}(a)\le\alpha$ and $P_{N,c}(d)\le\beta$ in \eqref{rep}, with $a,d>0$ and $0<\alpha,\beta<1$. Then
\begin{equation}\label{trade}
 \Phi^{-1}(1-\alpha)+\Phi^{-1}(1-\beta)
 \le \frac{\sqrt N(a+d)}{K_{b+c}} .
\end{equation}
\end{lem}
\begin{proof}
For any $\eta>0$ choose two anchors, of budgets $b$ and $c$, with target separation $a+d+\eta$ and observation distance $(a+d+\eta)/K_{b+c}$. The maximum defining the gain is attained by finite-dimensional linear algebra. The anchors correspond to fixed additive offsets throughout the repetitions. The two closed target balls are disjoint, so deciding for the first mean when the estimate belongs to its ball gives testing errors bounded by $\alpha,\beta$. In the whitened stacked experiment the distance of the two means is $\Delta=\sqrt N(a+d+\eta)/K_{b+c}$. Among tests whose first error is at most $\alpha$, thresholding the likelihood ratio minimizes the second error. Indeed, the difference between the threshold rule and any competing rejection probability has the same weak sign as the likelihood ratio minus the threshold. Integrate their product under the first law and use the first error constraint. The relevant projection is standard normal at the first mean and shifted by $\Delta$ at the second. Hence $\beta\ge\Phi(\Phi^{-1}(1-\alpha)-\Delta)$. Let $\eta$ decrease to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:exp}]
Apply the Lipschitz rule of Theorem~\ref{th:prof} to the sample mean. Its error is at most $K_{b+B}|\bar e|$ pathwise. Hence
\[
 P_{N,b}(a)\le \Pr\{\chi_m>\sqrt N a/K_{b+B}\}.
\]
The logarithm of the right side divided by $Na^2$ tends to $-1/(2K_{b+B}^2)$ when $Na^2\to\infty$, by integration of the chi density. For the reverse inequality take $c=B$, $d=\eta a$ in \eqref{trade}. By consistency the second quantile is eventually nonnegative. Thus $P_{N,b}(a)$ is at least the standard normal upper tail at $\sqrt N a(1+\eta)/K_{b+B}$. The logarithmic limit and then $\eta\downarrow0$ give the assertion. At $b=B$ take $c=B$ and $d=a$ to get the standard normal lower bound at $\sqrt N a/K_{2B}$ without consistency.
\end{proof}

\section{Learning an unrestricted covariance}\label{sec:unknown}

Now the estimator knows neither the scale nor the shape of $\Sigma$. A uniform comparison at a fixed absolute threshold degenerates when all variances grow. Instead measure the threshold in units of the inverse gain for the true covariance. For any estimator $g$, put
\begin{equation}\label{normalized}
 \mathcal R_{N,b,j}(g,t)=
 \sup_{\Sigma>0}P_{N,b}^{\Sigma}\big(g,t K_j(\Sigma)\big),
 \qquad t>0,
\end{equation}
where the superscript specifies the law in \eqref{rep}. We use $j=b+B$ for comparison with Theorem~\ref{th:exp}. Other choices will quantify what more redundancy buys for a vector target.

Identify $\ran T$ isometrically with $\R^q$, $q=\rank T$. For a set $G$ of omitted channels write $S=G^c$, let $m_S$ count the surviving scalar coordinates and put
\[
 r(G)=m_S-\rank A_S,\qquad r_j^-=\min_{|G|=j} r(G),\qquad
 r_j^+=\max_{|G|=j}r(G),\qquad r_0=r(\varnothing).
\]
Thus $r(G)$ counts independent linear contrasts with known zero mean on the retained coordinates. It decreases weakly on enlarging $G$. We consider indices $j$ for which $K_j$ is finite. For $0<r<N$ define
\begin{equation}\label{beta}
 U_{N,r}\sim\operatorname{Beta}\big((N-r)/2,r/2\big),\qquad
 H_{N,q,r}(t)=\Pr\{\chi_q>t\sqrt{N U_{N,r}}\},
\end{equation}
using independent variables. Put $U_{N,0}=1$ and $U_{N,r}=0$ for $r\ge N$. In particular $H$ increases weakly with $r$, as is seen by taking $U$ to be the sum of the first $(N-r)_+$ squared coordinates of a uniform point on the unit sphere in $\R^N$.

\begin{thm}[Finite-sample bounds without covariance information]\label{th:beta}
For any $N,b,j$ and every estimator, even randomized,
\begin{equation}\label{beta-lower}
       \mathcal R_{N,b,j}(g,t)\ge H_{N,q,r_j^-}(t).
\end{equation}
The estimators in the following upper bounds use no threshold or covariance information.
\begin{enumerate}
\item If $j\ge(q+1)b$, one estimator for this $b,j$ satisfies
\begin{equation}\label{beta-fixed}
      \mathcal R_{N,b,j}(g,t)\le \binom{M}{j}H_{N,q,r_j^+}(t).
\end{equation}
In particular for $b=j=0$ the minimax tail for every linear target is $H_{N,q,r_0}(t)$ at every $t$.
\item If $K_{(q+1)B}<\infty$, a single estimator $g_*$ satisfies for all $b\le B$
\begin{equation}\label{beta-adapt}
     \mathcal R_{N,b,b+qB}(g_*,t)\le
     \bigg(\sum_{i=0}^{b+qB}\binom{M}{i}\bigg)H_{N,q,r_0}(t).
\end{equation}
For a scalar target this uses $b+B$ erasures under the original kernel condition.
\end{enumerate}
\end{thm}

The regression underlying \eqref{beta} is classical. Halperin \cite{Hal} studied the common mean of correlated Gaussian coordinates. For random-design regression, El Hanchi, Maddison and Erdogdu \cite[Theorem 3]{EME} establish minimax quantile results for prediction losses using Gaussian priors. Here the loss concerns only an intercept, normalized by a covariance-dependent gain after erasures. The lower bound requires a regression experiment that retains its precision on \emph{every} allowed survivor set.

\begin{proof}
First use a fixed clean subarray $S$. Invertibly transform a reading on it into $(Y',Z)$ where the means of $Y'$ run freely over $\R^{\rank A_S}$, $\E Z=0$, and the first $q$ components $X'$ of $Y'$ have mean $Tx$. This is possible because the target factors through $A_S$ with rank $q$. Choose coordinates on $\ran A_S$ starting with that factor, then complementary coordinates vanishing there. Gaussian regression gives
\[
 X'=Tx+C Z+\xi,\qquad \xi\sim N(0,\Omega),\quad \xi\ \text{independent of }Z.
\]
The gain $k_G$ for this one erasure satisfies $k_G^2=\lambda_{\max}(\Omega)$. Indeed, the precision quadratic form on a mean shift $(v,0)$ uses the inverse conditional covariance of $Y'$ given $Z$. Minimizing over the free last entries of $v$ leaves the inverse of its first $q$-coordinate covariance $\Omega$.

Let $\widehat\theta_G$ be the ordinary least squares intercept from $X'$ on $Z$. For $r=r(G)<N$, conditional on the $N\times r$ regressor matrix $Z_N$ its error is centered normal with covariance
\[
             \frac{\Omega}{\mathbf 1^{\mathsf T}(I-P_{Z_N})\mathbf 1},
\]
where $P_{Z_N}$ projects onto its columns. The denominator divided by $N$ has law $U_{N,r}$ by orthogonal invariance of that column span. This gives a tail at $t k_G$ bounded by $H_{N,q,r}(t)$. Use zero whenever the regression lacks full column rank, including on arbitrary faulty data. For $r\ge N$ the bound is then trivial.

For \eqref{beta-fixed}, for each $D$ of size at most $b$ form the convex hull of $\widehat\theta_G$ over $G\supseteq D$ of size $j$. Every $q+1$ or fewer hulls contain a common point, since the union of their masks can be enlarged to size $j$. By Helly's theorem all hulls intersect. Use their common point of smallest norm. For \eqref{beta-adapt}, take all $D$ of size at most $B$ and the hull over
\[
            G=D\cup F_1\cup\cdots\cup F_q,\qquad |F_i|\le B.
\]
The same argument applies using the union itself. These are finite convex programs with Borel selections, for instance by semialgebraicity in the fitted points. In one dimension intersect the intervals and take any point, such as their common interval's midpoint. For the true $D$ all fits in its hull use clean data and $k_G\le K_j$ with the stated $j$. Bound all clean fits at once on the underlying Gaussian array and take a union bound. This also covers a data-dependent choice of $D$.

For the converse, it is enough to consider estimates in $\ran T$ by orthogonal projection. Take $r=r_j^-$. Fix a right inverse $R$ of $T$ on its range. Choose a single $m\times r$ matrix $V$ whose columns restricted to each $S$ with $|S^c|\le j$ are independent modulo $\ran A_S$. Such a matrix with independent standard normal entries works almost surely, by the definition of $r$ and finiteness of the list. Consider the regression experiment
\[
       Z\sim N(0,I_r),\qquad X'=\theta+C Z+\xi,\qquad
       \xi\sim N(0,I_q)\ \text{independent of }Z,
\]
repeated $N$ times, with $\theta,C$ unrestricted. From each pair simulate a fault-free reading
\[
          Y=AR X'+V Z+\delta W,\qquad W\sim N(0,I_m)
\]
with fresh independent $W$ and $\delta>0$. Its state is $R\theta$ and its covariance $\Sigma_{C,\delta}$ is positive definite. For each $S$ there is a linear map $L_S$ with $L_S A_S=T$ and $L_S V_S=-C$, since the prescribed actions agree on the direct sum. Thus
\[
  K_j(\Sigma_{C,\delta})^2
    \le 1+\delta^2\max_{|S^c|\le j}\|L_S\|_{\rm op}^2.
\]
Indeed $L_SY_S$ has error $\xi+\delta L_SW_S$, and any unbiased linear map bounds the gain by its noise operator norm. The maps can be chosen affine in $C$.

Give the entries of $(\theta,C)$ independent $N(0,\tau^2)$ priors. For any $s>t$, the risk in \eqref{normalized} is at least the Bayes error probability in the regression experiment at threshold $s$, less the prior probability that $t K_j(\Sigma_{C,\delta})>s$. This follows by simulating the estimator, using no faults. The subtracted term tends to zero as $\delta\downarrow0$ for fixed $\tau$. With $D_N=[\mathbf 1,Z_N]$, the posterior of $\theta$ is normal with covariance
\[
        v_\tau I_q,\qquad
        v_\tau=[(D_N^{\mathsf T}D_N+\tau^{-2}I)^{-1}]_{11}.
\]
The posterior mean maximizes the probability of every ball of fixed radius, by integrating the concentric ball level sets of the density. As $\tau\to\infty$, $v_\tau$ tends almost surely to the reciprocal of $\mathbf 1^{\mathsf T}(I-P_{Z_N})\mathbf 1$ if $r<N$. If $r\ge N$, the columns of $Z_N$ span $\R^N$ almost surely, so the nullspace of $D_N$ contains a vector with nonzero first coordinate and $v_\tau\to\infty$. Bounded convergence followed by $s\downarrow t$ proves \eqref{beta-lower}.
\end{proof}

\begin{thm}[Transition in the optimal exponent]\label{th:transition}
Fix the design and let $j\ge(q+1)b$ with $K_j<\infty$. If $r_j^->0$, the optimal exponent for \eqref{normalized} is
\begin{equation}\label{phase}
 \lim_{N\to\infty}-N^{-1}\log\inf_g\mathcal R_{N,b,j}(g,t)
 =\Psi(t)=
 \begin{cases}t^2/2,&0<t\le1,\\[2pt]1/2+\log t,&t>1.\end{cases}
\end{equation}
When $K_{(q+1)B}<\infty$, the estimator $g_*$ attains this simultaneously at $j=b+qB$ for every $b$ with $r_j^->0$. In particular $q=1$ and $r_{2B}^->0$ give simultaneous optimality at all $b+B$ and all thresholds. In the separate case $r_j^+=0$, the fixed-$j$ exponent is $t^2/2$ throughout.

When $r_j^-=r_j^+=r>0$, the fixed-$j$ minimax tail has order, up to positive constant factors,
\begin{equation}\label{powers}
 e^{-N\Psi(t)}N^{q/2-1}
 \begin{cases}
 1,&0<t<1,\\ N^{r/4},&t=1,\\ N^{(r-1)/2},&t>1 .
 \end{cases}
\end{equation}
\end{thm}
\begin{proof}
It suffices to evaluate \eqref{beta} for fixed positive $r,q$. On each $[c,1]$ with $0<c<1$, integration of the chi density and the beta normalizing constant give the integral there up to constant factors as
\[
 N^{q/2-1+r/2}\int_c^1 (1-u)^{r/2-1}
         e^{-N\phi_t(u)}\,du,\qquad
 \phi_t(u)=\tfrac12(t^2u-\log u).
\]
Indeed the chi tail at $z$ is comparable to $z^{q-2}e^{-z^2/2}$ as $z\to\infty$ and the inverse beta constant is of order $N^{r/2}$. The contribution below $c<1/2$ is at most a polynomial times $c^{(N-r)/2}$, negligible for small enough $c$. The minimum is at $u=\min(1,t^{-2})$, with value $\Psi(t)$. Near that point the excess over the minimum is comparable respectively to $1-u$, $(1-u)^2$, or $(u-t^{-2})^2$ in the three regimes. Integration on these scales gives factors $N^{-r/2}$, $N^{-r/4}$, $N^{-1/2}$ respectively, proving \eqref{powers}. For $r=0$ use the chi tail directly. Apply Theorem~\ref{th:beta}.
\end{proof}

\begin{cor}[Classification for scalar channels]\label{cor:classification}
Suppose each channel is one coordinate. Then $r_0=m-\rank A\ge j$ whenever $K_j<\infty$. For every $j\ge(q+1)b$ with finite gain,
\begin{equation}\label{sharpbeta}
 H_{N,q,r_0-j}(t)\ \le\ \inf_g \mathcal R_{N,b,j}(g,t)
 \ \le\ \binom{m}{j} H_{N,q,r_0-j}(t).
\end{equation}
A single estimator for this $b,j$ gives the upper bound for all $t$. Thus the fixed-design exponent and polynomial orders depend on the residual dimension $r_0-j$ alone for given $q$. For one contrast at $b=B$ the exponent is quadratic throughout if $m-\rank A=2B$, and is \eqref{phase} if $m-\rank A>2B$. In the latter case $g_*$ attains \eqref{phase} simultaneously for all $b$ at $j=b+B$. No independence assumption on the rows of $A$ is needed.
\end{cor}
\begin{proof}
Let $V$ have columns forming a basis of $\ker A^{\mathsf T}$. For each scalar component $T_i$ the coefficient vectors with $c^{\mathsf T}A=T_i$ have form $c=c_i^0+Vz$. The equations $c_G=0$ are consistent for every $|G|\le j$ by identifiability. If $j>r_0$, impose zero first on $r_0$ independent rows of $V$ and then on each additional row in turn. Uniqueness forces $c=0$, impossible for a nonzero target component.

For each $|G|=j$, take a basis of the rows $V_G$ and enlarge it using other rows to an independent set indexed by $H$ of size $j$. For every component, $c_H=0$ now implies $c_G=0$, since the omitted equations on $G$ are consistent linear consequences of the basis equations. The same implication holds for all zero-mean contrasts, by applying the argument to the homogeneous equations. Moreover $r(H)=r_0-j$, since the contrasts vanishing on $H$ correspond to $\ker V_H$. In general $r(G)=r_0-\rank V_G$, so $r_j^-=r_0-j$.

In the fixed-budget construction replace the fit for $G$ by the fit for this $H$. Its responses and regressors are all linear forms vanishing on $G$, so it is unchanged by faults in $G$ even when $G$ is not contained in $H$. Its clean tail uses $k_H\le K_j$ and $r(H)=r_0-j$. The same hull argument proves \eqref{sharpbeta}. Apply the tail calculation of Theorem~\ref{th:transition}.
\end{proof}

For instance, let $A$ have $m$ scalar rows and $n$ columns, any $n$ rows independent, with $m\ge n+2B$. For one contrast at $b=B$, $r=m-2B-n$. At $m=n+2B$ the quadratic exponent holds throughout. One additional reading gives the transition in \eqref{phase}. The comparison is in units of each design's own $K_{2B}(\Sigma)$. At large thresholds the randomness of the fitted regression intercept changes the rate even when $B=0$.

\begin{cor}[Growing residual dimension]\label{cor:growing}
Allow the design, $q,b,j$ and $B$ to vary. Suppose $j\ge(q+1)b$,
$\log \binom{M}{j}=o(N)$, $q/N\to\rho\ge0$, and both $r_j^\pm/N\to\kappa\in[0,1)$ with $r_j^->0$ eventually. The minimax exponent at the prescribed $j$ is
\begin{equation}\label{growing}
 \frac12\inf_{0<u<1}
 \left\{(1-\kappa)\log\frac{1-\kappa}{u}
 +\kappa\log\frac{\kappa}{1-u}+h_\rho(t^2u)\right\},
\end{equation}
where $h_\rho(w)=0$ for $w\le\rho$ and $h_\rho(w)=w-\rho-\rho\log(w/\rho)$ otherwise, with zero multiples interpreted by continuity. It is positive precisely when $t^2(1-\kappa)>\rho$. At $j=b+qB$ the same conclusion holds for $g_*$ if $r_0/N\to\kappa$, $K_{(q+1)B}<\infty$ and the logarithm of the sum in \eqref{beta-adapt} is $o(N)$. For scalar channels the fixed-budget conclusion only requires $(r_0-j)/N\to\kappa$ with $r_0>j$ eventually in place of the two residual dimension conditions.
\end{cor}
\begin{proof}
Write $U=X/(X+Y)$ with independent chi-squares of degrees $N-r,r$, and let $W$ be an independent chi-square of degree $q$. For degrees $d_N\ge1$ with $d_N/N\to a$, the chi-square divided by $N$ has rate $(x-a-a\log(x/a))/2$ for $x>0$, with the lower semicontinuous limit at zero. Indeed Stirling's formula in the gamma density gives uniform logarithmic convergence on compact positive intervals, including $a=0$. The moment generating function bounds upper tails exponentially with arbitrarily large rate as the endpoint grows, and likewise near zero for $a>0$ using a negative argument. For $a=0$ the probability bound one at zero suffices. Independence gives the sum of the three rates by finite box covers and interior boxes. In $X/N=u v$, $Y/N=(1-u)v$ the first two rates sum to half the two logarithmic terms in \eqref{growing} plus $(v-1-\log v)/2$. Minimize at $v=1$ and then over $W/N\ge t^2u$. All finite boundary infima are approached by positive triples with strict inequality, since $1-\kappa>0$. This proves the claimed limit using Theorem~\ref{th:beta} and \eqref{sharpbeta}. The first two terms vanish only at $u=1-\kappa$, allowing the endpoint.
\end{proof}

\section{All simultaneous exponent requirements}\label{sec:region}

The normalized problem is one choice of objective. A calibration study may instead specify a family of covariances, with distinct tolerances and rates. We give a necessary and sufficient criterion for any list of such requirements. It applies to vector targets at the original $b+B$ normalization as well as to absolute tolerances.

A requirement $(\Sigma,b,a,\ell)$ asks that
\[
 \liminf_{N\to\infty}-N^{-1}\log P_{N,b}^{\Sigma}(g_N,a)\ge\ell,
 \qquad \Sigma>0,\quad 0\le b\le B,\quad a,\ell>0.
\]
Take any collection, including a continuum. At a hypothetical full mean $y$ and covariance $Q\succeq0$, take every requirement, $|D|\le b$, $S=D^c$, and state $x$. Write $C=\Sigma_{SS}$ and define
\begin{equation}\label{KL}
 2I_S=\|C^{-1/2}(y_S-A_Sx)\|^2+
 \operatorname{tr}(C^{-1}Q_{SS})-m_S-\log\det(C^{-1}Q_{SS}),
\end{equation}
setting $I_S=\infty$ for singular $Q_{SS}$. Thus $I_S$ is the relative entropy on the retained coordinates from the hypothetical law to the model law. Impose the ball with center $Tx$ and radius $a$ whenever $I_S<\ell$.

\begin{thm}[The exponent region]\label{th:region}
A single sequence of estimators satisfies all requirements if and only if at every $(y,Q)$ the imposed balls intersect. It suffices to test lists of at most $q+1$ balls. When feasible, a Borel function of the sample mean and empirical covariance with divisor $N$ works for the entire collection. For $N>m$ it gives the uniform finite-sample guarantee
\begin{equation}\label{KLn}
 P_{N,b}^{\Sigma}(g_N,a)\le
 C_m\bigg(\sum_{i=0}^{b}\binom{M}{i}\bigg)
 N^{m(m+3)/4}e^{-(N-m-1)\ell}
\end{equation}
with $C_m$ depending only on $m$. Failure of the test rules out even randomized full-sample estimators.
\end{thm}
\begin{proof}
Work in $\ran T$ and apply Lemma~\ref{lem:ball}. When feasible, take the minimum norm point of the intersection, using zero for no constraints. Its feasible graph is closed, since for each fixed ball the set where it is imposed is relatively open. To see Borel measurability, the sublevel sets of the minimum norm are projections of closed sets with the output in a compact ball, hence closed. The same is true if the output is also confined to any closed set and an empty minimum is taken as infinity. Equality of the two minimum values tests membership of the unique minimizer in that closed set.

For the true mask, the mean and covariance on $S$ are unaffected. The distribution of $I_S$ there depends only on $d=m_S$ and $N$, by standardization. In the standardized variables $(z,H)$ the joint density of the empirical mean and covariance is proportional to
\[
    (\det H)^{-(d+2)/2}e^{-N I(z,H)},\qquad
    2I(z,H)=\|z\|^2+\operatorname{tr}H-d-\log\det H.
\]
Indeed rotating the sample index separates the mean and $N-1$ independent standard Gaussian rows with Gram matrix $NH$. By Gram--Schmidt the triangular factor $R$ has independent standard normal entries above the diagonal and independent $\chi_{N-i}$ entries at diagonal positions $i$. The Jacobian of $R\mapsto R^{\mathsf T}R$ on upper triangular factors with positive diagonal is $2^d\prod_i R_{ii}^{d+1-i}$ by successive columns. This gives the displayed determinant power. The normalizing integral is bounded below by $c_d N^{-d(d+3)/4}$ on a ball of radius $1/(2\sqrt N)$ about $(0,I_d)$ by Taylor's formula. On $I\ge\ell$ bound the integrand by the one at sample size $m+1$ times $e^{-(N-m-1)\ell}$. The latter normalizing integral is finite. A union bound on the original clean array gives \eqref{KLn}.

Conversely take a failing list and perturb $Q$ to $Q+\epsilon I_m$ if necessary, preserving all strict inequalities. Let $L=\mathcal N(y,Q)$ denote the resulting common Gaussian law, with the perturbed covariance now called $Q$. For list entry $i$, form a law $L_i$ using the model marginal on $S_i$ and the conditional law of $L$ on its complement given $S_i$. It is allowed by \eqref{rep}, by retaining the good readings and filling in the remaining coordinates conditionally. Independent randomization in this construction is also a mixture of deterministic fault rules. The relative entropy from $L$ to $L_i$ is $I_{S_i}$ since the conditional factors cancel. Under $L^{\otimes N}$ the log likelihood ratio against $L_i^{\otimes N}$ divided by $N$ converges in probability to $I_{S_i}$. Choose any number strictly between this and $\ell_i$. On the event that the log ratio divided by $N$ is below this number, the assumed exponent makes the probability under $L^{\otimes N}$ of missing ball $i$ tend to zero by change of measure. Independent estimator randomness leaves that ratio unchanged. A finite union bound now contradicts empty intersection.
\end{proof}

For a common requested exponent the test gives a variational formula. Minimize $\max_i I_{S_i}$ over $(y,Q)$ and lists of at most $q+1$ model entries whose target balls have empty intersection, taking an infimum and allowing repetitions of a requirement. The result is the optimal common exponent, with the endpoint included by the strict trigger. For fixed model entries the inner problem in $(y,Q)$ is convex.

\begin{cor}[Scalar tradeoffs with different covariance matrices]\label{cor:trade}
For $q=1$, take every pair of requirements, allowing identical ones, and all their masks $D_1,D_2$. Write $G=D_1\cup D_2$, $S=G^c$, $C_i=(\Sigma_i)_{SS}$ and $C(s)=(1-s)C_1+s C_2$. Denote by $k_G(C(s))$ the gain on $S$ with this covariance. The criterion of Theorem~\ref{th:region} is equivalent to
\begin{equation}\label{chernoff}
 \max_{0\le s\le1}
 \left\{
 \frac12\log\frac{\det C(s)}{(\det C_1)^{1-s}(\det C_2)^s}
 +\frac{s(1-s)(a_1+a_2)^2}{2 k_G(C(s))^2}
 -s\ell_1-(1-s)\ell_2\right\}\ge0
\end{equation}
for every such pair. For a common $\Sigma$, all mask tests for that pair reduce to
\begin{equation}\label{scalarpair}
 a_1+a_2\ge K_{b_1+b_2}(\Sigma)\big(\sqrt{2\ell_1}+\sqrt{2\ell_2}\big).
\end{equation}
\end{cor}
\begin{proof}
Only pairs matter for intervals. A common Gaussian law can trigger both constraints if and only if this is possible on $S$ alone. Marginalization reduces relative entropy. Conversely, extend the common marginal using the two models' conditional laws independently on $D_2\setminus D_1$ and $D_1\setminus D_2$, with any independent nonsingular Gaussian on $D_1\cap D_2$. The two relevant entropies are preserved.

It suffices to consider $T(x_1-x_2)\ge a_1+a_2$, since negating the states and the common mean preserves both entropies. Strict inequality gives disjoint balls, and equality with both entropy tests strict allows a small perturbation to strict separation. The set obtained by allowing arbitrary nonnegative increments in the pairs $(I_1-\ell_1,I_2-\ell_2)$ on $S$ is convex by \eqref{KL} in the two states and the common moments with this linear restriction. It misses the open negative quadrant precisely when some probability weights $(s,1-s)$ give nonnegative weighted infimum, by separation.

For fixed states the minimum of $s I_1+(1-s)I_2$ over common Gaussian laws is minus the logarithm of the integral of the product of the two model densities to powers $s,1-s$. Indeed the normalized product is Gaussian and the excess is relative entropy to it. This is the classical Chernoff calculation \cite{Cher}. Completing the square gives the determinant term in \eqref{chernoff} plus
$s(1-s)\|C(s)^{-1/2} A_S(x_1-x_2)\|^2/2$.
Minimization over the oriented difference gives \eqref{chernoff}. For common covariance the determinant term vanishes. Minimize $\ell_1/(1-s)+\ell_2/s$ over $0<s<1$ and maximize the gain over the two masks to get \eqref{scalarpair}.
\end{proof}

\subsection{When can the covariance be ignored?}
Consider a family $\mathcal C$ of positive definite matrices. More generally than the optimal rates in Theorem~\ref{th:exp}, prescribe a finite positive gain $L_{\Sigma,b}$ for each $\Sigma\in\mathcal C$ and $b\le B$.

\begin{thm}[Simultaneous quadratic rates]\label{th:free}
There is an estimator sequence with exponent at least $a^2/(2L_{\Sigma,b}^2)$ for all $\Sigma\in\mathcal C$, $0\le b\le B$ and $a>0$ if and only if a single Borel map $g$ satisfies
\begin{equation}\label{free}
 \|g(y)-Tx\|\le L_{\Sigma,b}\|\Sigma^{-1/2}(y-Ax-f)\|
 \qquad(f\in E_D,\ |D|\le b)
\end{equation}
for all these models and all $y,x$. The map on the sample mean then attains the requested rates.

For $q=1$, this holds if and only if for every pair $(\Sigma_i,b_i,D_i)$, $|D_i|\le b_i$, there is a vector $c$ on $S=(D_1\cup D_2)^c$ with
\begin{equation}\label{pair-blue}
         c^{\mathsf T}A_S=T,\qquad
         c^{\mathsf T}(\Sigma_i)_{SS}c\le L_{\Sigma_i,b_i}^2
         \quad(i=1,2).
\end{equation}
In particular at $B=0$ a scalar target retains all known-covariance optimal exponents precisely when the best linear unbiased coefficient is the same for every covariance in $\mathcal C$.
\end{thm}
\begin{proof}
Sufficiency of \eqref{free} follows from the chi bound. For necessity fix $y$ and a finite list of its constraints. In each entry enlarge the requested radius on the right by $\epsilon>0$, calling the result $a_i$. Use the test of Theorem~\ref{th:region} at mean $h y$, covariance $I_m$, state $h x_i$, threshold $h a_i$ and the corresponding quadratic rate. For all large $h$ each constraint is imposed. Indeed the mean contribution to twice the entropy is at most $h^2\|\Sigma_i^{-1/2}(y-Ax_i-f_i)\|^2$ by minimizing over the omitted entries, while the covariance contribution is constant. Divide the resulting common point by $h$ and pass to $\epsilon\downarrow0$ by compactness. Finite intersection gives all constraints, and the closed graph argument of Theorem~\ref{th:region} gives a Borel choice.

For a scalar target the pointwise constraints are intervals. A coefficient in \eqref{pair-blue} puts $c^{\mathsf T}y_S$ in both intervals by Cauchy--Schwarz, so the pair tests suffice. Conversely, fix two models, write $C_i=(\Sigma_i)_{SS}$ and $L_i=L_{\Sigma_i,b_i}$. The interval condition implies
\[
 |Tu|\le L_1\|C_1^{-1/2}v_1\|+L_2\|C_2^{-1/2}v_2\|
             \qquad(v_1+v_2=A_Su).
\]
Indeed take states $u,0$ with residuals $-v_1,v_2$ on $S$. Extend each residual to minimize its own full norm. Off $S$, at most one reading is constrained at each coordinate, so the two extensions admit a common report using the respective free offsets. The infimum over decompositions is a norm on $\R^{m_S}$, the unit ball being the convex hull of the two summand unit balls. The functional $A_Su\mapsto Tu$ has norm at most one for this norm. A Hahn--Banach extension gives \eqref{pair-blue} by testing each summand separately. For $B=0$ and $L_{\Sigma,0}=K_0(\Sigma)$ the feasible coefficient for a single covariance uniquely minimizes the strictly convex variance among unbiased rows, by the same duality. Pairwise agreement is therefore global agreement.
\end{proof}

For example, take two independent readings of a common scalar mean, with the variance pair either $(1,4)$ or $(4,1)$. The optimal rows $(4,1)/5$ and $(1,4)/5$ differ. The least common factor multiplying the known gains in \eqref{free} is $5/4$. Indeed symmetry and convexity minimize the larger variance at the equal weights, giving $5/4$ in place of $4/5$ for the variance. Thus even two possible calibrations can entail a loss at fixed thresholds.

\subsection{Moderate deviations with no covariance calibration}
At shrinking thresholds the full vector target admits the $b+B$ gain for every covariance. Here is a direct construction requiring only the original kernel condition.

\begin{thm}[Uniform moderate deviations]\label{th:moderate}
For fixed design there is a single covariance-independent rule $g$ of the two empirical moments such that, for every $b\le B$ and $t_N\downarrow0$ with $Nt_N^2\to\infty$,
\[
 -\log \mathcal R_{N,b,b+B}(g,t_N)\sim Nt_N^2/2 .
\]
This is the minimax logarithmic rate even among estimators tuned to $b$ and $t_N$.
\end{thm}
\begin{proof}
At empirical moments $(y,Q)$ write $Q=UU^{\mathsf T}$ with $U=Q^{1/2}$. For each mask $D$ of size at most $B$ with $Q_{SS}>0$, $S=D^c$, and every $x$, impose the ball about $Tx$ of radius
\[
 L_D\|v_{D,x}\|,\qquad
 v_{D,x}=U_S^{\mathsf T}Q_{SS}^{-1}(y_S-A_Sx),\qquad
 L_D=\max_{|F|\le B} k_{D\cup F}(Q_{(D\cup F)^c,(D\cup F)^c}).
\]
For two entries the difference of their $v$'s, multiplied by the rows of $U$ common to the two retained sets, gives the corresponding difference of predicted readings up to sign. The norm of that difference of $v$'s is at least the minimum norm of a preimage, which is the common covariance norm of the reading difference. Thus target distance is at most the smaller slope times the distance between the two $v$'s. The integral argument of Theorem~\ref{th:prof} proves intersection, and the minimum norm choice is Borel by semialgebraicity.

On the underlying clean array let $Q^0$ be its empirical covariance. If $(1-\delta)\Sigma\preceq Q^0\preceq(1+\delta)\Sigma$ for $0<\delta<1/2$, the ball for the true state and mask has radius at most
\[
 K_{b+B}(\Sigma)\sqrt{(1+\delta)/(1-\delta)}\,|\bar e|.
\]
This follows by restriction to the good submatrices in both factors. The exceptional probability is at most $C_m e^{-c_m N\delta^2}$ with positive constants depending only on $m$. Indeed whiten, use a fixed $1/4$-net of the unit sphere and apply the chi-square moment generating function to the directional variances with $N-1$ degrees of freedom. A symmetric matrix has norm at most twice its largest absolute quadratic form on that net by approximation of a unit eigenvector. Take $\delta=\sqrt{t_N}$ and use the chi tail for the mean. The reverse bound holds for every rule by \eqref{beta-lower} and $U_{N,r}\le1$.
\end{proof}

\section{How many masks must be compared?}\label{sec:helly}

The convex hull construction in Theorem~\ref{th:beta} uses $q+1$ masks. Fewer masks permit a controlled increase in the radius. The same geometric fact sharpens the projection bounds below. The equal-radius comparison is related to the successive circumradii in Henk \cite{Henk}. Here the balls can have arbitrary radii.

\begin{lem}[Expansion from small intersections]\label{lem:expand}
Let $2\le h\le q+1$. If every subfamily of at most $h$ closed balls in $\R^q$ intersects, all the balls intersect after multiplying their radii by
\begin{equation}\label{expansion}
          \gamma_h=\sqrt{\frac{hq}{(h-1)(q+1)}}.
\end{equation}
This factor is sharp.
\end{lem}
\begin{proof}
Consider $s\ge3$ balls, every $s-1$ of which intersect. Assume positive radii $r_i$, by adding a common positive amount and passing to the limit. Write $z$ for a minimizer of $\max_i\|z-u_i\|/r_i$ and $\lambda$ for the minimum. If $\lambda>1$, the minimizer lies in the convex hull of the active centers by separation. No proper sublist can suffice for this representation. Indeed its weighted variance about $z$ would be $\lambda^2$ times its weighted squared radius, contradicting Lemma~\ref{lem:ball}. Thus all are active and $z=\sum\alpha_i u_i$ with all weights positive and of sum one.

Put $A_0=\sum\alpha_i r_i^2$. Delete entry $i$ and use the remaining weights without normalization. Their sum of squared distances about their own mean is $\lambda^2(A_0-\alpha_i r_i^2/(1-\alpha_i))$. By intersection this is at most $A_0-\alpha_i r_i^2$. With $d=\lambda^2-1$ this implies
\[
 1=\sum_i\frac{\alpha_i r_i^2}{A_0}
 \ge \sum_i\frac{d(1-\alpha_i)}{d+\alpha_i}
 \ge \frac{d(s-1)}{d+1/s}
\]
by convexity. Thus $\lambda^2\le (s-1)^2/(s(s-2))$. Multiply these bounds for $s=h+1,\ldots,q+1$ and apply Lemma~\ref{lem:ball}. Equality occurs for the vertices of a regular $q$-simplex with each radius set to the circumradius of an $(h-1)$-face, by the simplex circumradius formula obtained from \eqref{variance} with uniform weights.
\end{proof}

\begin{cor}[Vector estimates without calibration]\label{cor:vector}
For $2\le h\le q+1$ and $K_{h B}<\infty$ a covariance-independent estimator satisfies
\[
 \mathcal R_{N,b,j}(g,\gamma_h t)\le
    \bigg(\sum_{i=0}^j\binom{M}{i}\bigg) H_{N,q,r_0}(t),
 \qquad j=b+(h-1)B,\quad 0\le b\le B.
\]
In particular $h=2$ uses $b+B$ erasures for every target rank.
\end{cor}
\begin{proof}
For each $D$ take the list $\mathcal L_D$ of fitted points from Theorem~\ref{th:beta} using $G=D\cup F_1\cup\cdots\cup F_{h-1}$, $|F_i|\le B$. For every $u\in\R^q$ impose the ball with center $u$ and radius $\max_{z\in\mathcal L_D}\|z-u\|$. Any $h$ such balls share the fit on the complement of the union of their masks. Apply Lemma~\ref{lem:expand} and take a minimum norm common point of the expanded balls, a Borel choice by semialgebraicity. Use $u=Tx$ for the true mask and the same union bound as in \eqref{beta-adapt}.
\end{proof}

\subsection{Removing nuisance dimension from confidence bounds}

We return to known covariance. The chi bound can waste most of the information in a long record. We now give estimators whose guarantees use only low-dimensional projections. In this section $y$ is a \emph{single} vector as in \eqref{one}. It may also be a stack of observations with a common fault set. Whiten first, writing $A$ and $E_D$ for their whitened images. Let $\D$ be the family of sets of size at most $B$, and fix a right inverse $R$ of $T$ on $\ran T$. Identify this range isometrically with $\R^q$, $q=\rank T$. Put $J=AR$. For $D,F\in\D$ define
\begin{equation}\label{projection}
 V_{DF}=A\ker T+E_D+E_F,\qquad
 W_{DF}=\ran(P_{V_{DF}^{\perp}}J).
\end{equation}
Here $P$ denotes orthogonal projection. Every $W_{DF}$ has dimension $q$. Indeed, the map $P_{V_{DF}^{\perp}}J$ has minimum singular value $1/k_{DF}$, since optimizing the input with specified target and unrestricted faults gives precisely the distance to $V_{DF}$. In particular $P_{W_{DF}}J=P_{V_{DF}^{\perp}}J$.

Choose $2\le h\le q+1$. Let $\mathcal P_D$ consist of projections onto sums of $h-1$ spaces $W_{DF}$, allowing repetitions and $F=D$. Put
\[
 \rho_D(v)=\max_{P\in\mathcal P_D}\|Pv\|,\qquad
 \gamma_h=\sqrt{\frac{hq}{(h-1)(q+1)}}.
\]
Each projection kills the nuisance space $A\ker T+E_D$. The choice $h=2$ uses only pairs, while $h=q+1$ preserves the optimal exponent.

\begin{thm}[Projected confidence bounds]\label{th:proj}
A Borel estimator $g_h$ exists, computable by a finite semidefinite feasibility problem, with
\begin{equation}\label{proj}
 \|g_h(y)-Tx\|\le\gamma_h K_{b+B}\rho_D(e)
 \quad\text{whenever } y=Ax+f+e,\ f\in E_D,\quad |D|\le b .
\end{equation}
For standard Gaussian $e$ in whitened space let $J_0=|\D|$. With probability at least $1-\alpha$, simultaneously for all states, supports and fault values, the right side of \eqref{proj} is at most
\begin{equation}\label{conf}
 \gamma_h K_{b+B}\left(\sqrt{q(h-1)}+
                    \sqrt{2\log(J_0^h/\alpha)}\right).
\end{equation}
For a single prescribed support replace $J_0^h$ by $J_0^{h-1}$. For the mean in \eqref{rep} divide these bounds by $\sqrt N$.
\end{thm}
\begin{proof}
At $y$ require membership in all balls centered at $u\in\R^q$ of radii
\[
 r_D(u)=L_D\rho_D(y-Ju),\qquad L_D=\max_{F\in\D}k_{DF}.
\]
First consider a list of $s\le h$ such balls, with labels $D_i$ and centers $u_i$. For $s\ge2$, project $y-Ju_i$ onto the sum of $W_{D_iD_j}$ over $j\ne i$, obtaining $v_i$. Then $\|v_i\|\le\rho_{D_i}(y-Ju_i)$. Projecting $v_i-v_j$ onto $W_{D_iD_j}$ gives $P_{W_{D_iD_j}}J(u_j-u_i)$. Consequently
\[
              \|u_i-u_j\|\le\min(L_{D_i},L_{D_j})\|v_i-v_j\|.
\]
The integral argument in Theorem~\ref{th:prof}, with observation zero and anchors $v_i$, proves the variance test for this list. By Lemma~\ref{lem:ball} each list of at most $h$ balls intersects. Lemma~\ref{lem:expand} now gives simultaneous feasibility with radii multiplied by $\gamma_h$.

For the true target the projected residuals are precisely those of $e$. There are at most $J_0^h$ projections altogether, of rank at most $q(h-1)$. For $r$ coordinates, $\Pr\{\chi_r\ge\sqrt r+t\}\le e^{-t^2/2}$ follows from the chi-square moment generating function by optimizing the exponential bound and using $\log(1+s)\le s$. A union bound gives \eqref{conf}.

Here are details of the computation. Put $\lambda_D=\gamma_h L_D$. For each $D$ a candidate $g$ must satisfy
\[
 \sup_u\min_{P\in\mathcal P_D}
             \big\{\|g-u\|^2-\lambda_D^2\|P(y-Ju)\|^2\big\}\le0 .
\]
Each quadratic is concave in $u$, because $\lambda_D\|PJu\|\ge\|u\|$. Equivalently some convex combination of these quadratics is nonpositive everywhere. Indeed, the set of vectors dominated coordinatewise by the values at some $u$ is convex by concavity. It misses the open positive orthant precisely under the displayed condition. Separation gives nonnegative weights of sum one. Writing $Q_D=\sum_P w_{DP}P$, this condition is the linear matrix inequality
\begin{equation}\label{sdp}
 \begin{pmatrix}
 \lambda_D^2 [J,-y]^{\mathsf T}Q_D[J,-y] & [I,-g]^{\mathsf T}\\
 [I,-g] & I
 \end{pmatrix}\succeq0 .
\end{equation}
Take the Schur complement and homogenize, using continuity at last coordinate zero. Choosing the feasible $g$ of smallest norm gives a unique Borel rule. Indeed its graph is semialgebraic by real quantifier elimination, and inverse images of open balls are semialgebraic by projection.
\end{proof}

For a target of small rank this replaces even a very long record by projections of rank at most $q^2$. The number of masks still enters the computation. For fixed $B,h$ the number of matrices and their dimensions are polynomial in the problem dimensions. This is a formulation bound, with no strict feasibility assumption at the sharp constants.

\begin{cor}[Time-dependent linear observations]\label{cor:stack}
For each $N$ allow an arbitrary stacked design $A_N$, target $T_N$, known positive definite Gaussian covariance $\Sigma_N$, and one persistent set of faulty channels. Let $K_{j,N}$ denote the gains of the stack and let $q_N$, $J_{0,N}$ denote its target rank and number of masks. For a sequence $a_N>0$ assume
\[
 q_N^2+(q_N+1)\log J_{0,N}=o(a_N^2/K_{2B,N}^2).
\]
The rule of Theorem~\ref{th:proj} with $h=q_N+1$ satisfies, simultaneously in $b\le B$,
\[
 -\log P_{N,b}(a_N)\sim a_N^2/(2K_{b+B,N}^2).
\]
Every rule consistent through $B$ at all thresholds $\eta a_N$, $\eta>0$, has limsup ratio at most one. At $b=B$ this holds without consistency.
\end{cor}
\begin{proof}
The projected tail bound gives the lower bound on the negative logarithm since the dimension and log multiplicity terms are negligible. In \eqref{trade} use the stack as one observation, replacing $\sqrt N/K_{b+c}$ by $1/K_{b+c,N}$, then use the proof of Theorem~\ref{th:exp}.
\end{proof}

For example a trajectory $x_{t+1}=F_t x_t$ observed by $C_t x_t$ gives block rows $C_t F_{t-1}\cdots F_1$ acting on $x_1$, and the target may be the final state. Stacked Gaussian disturbances with known covariance are included when they enter the observation noise and the target is a fixed linear function of the unknown parameter. Estimating a random latent disturbance is a different loss.

\subsection{Two smaller convex evaluations}
For the scale-free deterministic bound, work in whitened coordinates. For each $D$ let $P_D$ project onto $H_D$, set $d_D=\|(I-P_D)y\|$, and regard $U_D$ as acting on $H_D$. The full family of anchor constraints for this $D$ is equivalent to
\begin{equation}\label{ellipse}
 g\in U_D P_D y+d_D (L_D^2 I-U_D U_D^{\mathsf T})^{1/2}\mathbb B ,
\end{equation}
where $\mathbb B$ is the closed unit ball. To see this, write $z=P_D y+v$ and test the error in every unit direction $w$. The infimum over $v$ of $L_D\sqrt{d_D^2+\|v\|^2}+\langle U_D^{\mathsf T}w,v\rangle$ is $d_D\sqrt{L_D^2-\|U_D^{\mathsf T}w\|^2}$ by one-variable minimization. These are the support function inequalities for \eqref{ellipse}, including singular shapes. This gives one second-order cone per mask. It gives a pointwise choice with the sharp error profile. The globally Lipschitz selection in Theorem~\ref{th:prof} imposes additional compatibility between observations.

For a known tolerance $\varepsilon$ put $r_D^*=\min_{|D|\le b\le B}r_b$ and discard $D$ when $d_D>\varepsilon$. Otherwise set $s_D^2=\varepsilon^2-d_D^2$, $w_D=g-U_D P_D y$. Require $\|w_D-U_Dv\|\le r_D^*$ for every $\|v\|\le s_D$. If $s_D=0$ use just $\|w_D\|\le r_D^*$. Otherwise impose for some $t\ge0$
\[
 \begin{pmatrix}
 (r_D^*)^2-t s_D^2&0&w_D^{\mathsf T}\\
 0&t I&-U_D^{\mathsf T}\\
 w_D&-U_D&I
 \end{pmatrix}\succeq0 .
\]
Indeed the Schur complement says that $(r_D^*)^2-\|w_D-U_Dv\|^2-t(s_D^2-\|v\|^2)$ is globally nonnegative. Necessity follows from the one-constraint S-lemma \cite{PT} since $v=0$ is strictly feasible. In either formulation take the smallest norm feasible point as before.

\section{Separately bounded vector readings}\label{sec:rows}

An individual tolerance on each channel changes the geometry, even when all sensors use the same scalar coefficients for each vector component. Let $a_1,\ldots,a_m$ and $t$ be rows of length $n$, and let $X\in\R^{n\times p}$. Observe vectors $y_e\in\R^p$ with
\begin{equation}\label{row}
                 \|a_eX-y_e\|\le l_e\quad(e\notin D),\qquad |D|\le b ,
\end{equation}
where $l_e\ge0$. The target is the single vector $tX$, with minimax Euclidean radius $R_p$. For a set $F$ let
\[
 d(F)=\sup\{t x: |a_e x|\le l_e\ (e\notin F)\},\qquad
 D_j=\max_{|F|\le j}d(F).
\]
Scalar absolute values are used here. The dual expression is the minimum of $\sum_{e\notin F} l_e |c_e|$ over $t=\sum_{e\notin F}c_e a_e$, with an empty minimum infinite. Assume $D_{2b}<\infty$.

\begin{thm}[Vector amplification]\label{th:jung}
For every design,
\begin{equation}\label{jung}
 D_{2b}=R_1\le R_p\le
 \min\left\{D_{(p+1)b},\sqrt{2p/(p+1)}\,D_{2b}\right\}.
\end{equation}
The dimension factor is sharp for each $p$, even for $b=1$. If all tolerances are positive and $D_0=D_{2b}$, the following test is necessary and sufficient:
\begin{equation}\label{flat}
                     R_p=D_{2b}\quad\Longleftrightarrow\quad
                     D_{(p+1)b}=D_{2b}.
\end{equation}
\end{thm}
\begin{proof}
For any two feasible explanations, apply a scalar dual representation outside the union of their faults. Their target distance is at most $2D_{2b}$. Conversely take scalar candidates $x,-x$ attaining $D_{2b}$, use the same zero report on their common constrained rows, and partition the exceptional set into two parts of size at most $b$ so that on each part just one candidate has to be fitted. Embedding along one direction proves the lower bound. If $D_{2b}$ is infinite, the same argument with arbitrarily large scalar values gives unbounded error.

For fixed observations the best error is the enclosing radius of the feasible targets. This follows by taking a center, which exists for any nonempty bounded set. By Lemma~\ref{lem:ball} its square is the supremum of $V_\alpha$ on at most $p+1$ targets. Each such list has a common linear estimate of radius $D_{(p+1)b}$ when this is finite, by the dual representation outside all its faults. Also \eqref{variance} bounds the variance by $2(1-\sum_i\alpha_i^2)D_{2b}^2$, giving Jung's factor \cite{Jung}.

For sharpness take $p+1$ unknown vector rows $X_i$, one measurement of each with tolerance zero and three copies of each pair sum $X_i+X_j$ with tolerance one. Estimate $\sum_i X_i$. After two erasures, at most two individual rows are missing and their sum is still measured if two are missing. Thus $D_2=1$ by the dual test and by a unit scalar supported on one missing row. Let $v_1,\ldots,v_{p+1}$ be the centered regular simplex of side two in $\R^p$. Use zero reports on individual rows and $(v_i+v_j)/2$ for the pair sums. The explanation with only $X_i=v_i$ nonzero has at most one exceptional report. Indeed the pair midpoints are at distance one from each of the two vertices and at distance $\sqrt{(p-1)/(p+1)}$ from zero. The resulting targets have radius $\sqrt{2p/(p+1)}$. Replacing zero tolerances by $\eta>0$ preserves these explanations and gives $D_2\le1+(p+1)\eta$, so positive tolerances approach the same factor.

For \eqref{flat} only necessity needs proof, with $p\ge2$. Suppose $F$, of size at most $(p+1)b$, has $d(F)>D_{2b}=D_0$. Take a maximizer $x_0$ with all constraints and a vector $x_1$ feasible off $F$ with $tx_1>D_0$. Put $\kappa=p/\sqrt{p^2-1}$. For a sufficiently small positive $\theta$, the convex combination $x=(1-\theta)x_0+\theta x_1$ obeys the original tolerances off $F$ and tolerances $\kappa l_e$ on $F$ by strict positivity.

Partition $F$ into $p+1$ fault sets of size at most $b$. Let $w_i$ be the vertices of a centered unit circumradius regular simplex. Use $X^i=xw_i^{\mathsf T}$ as the $i$th explanation. Off $F$ all its predicted readings fit zero. On an edge assigned to $i$, the $p$ other vertices have radius $1/\kappa$ about their centroid $-w_i/p$ since $\langle w_j,w_i\rangle=-1/p$ for $j\ne i$. Their scaled predictions thus admit a common report of tolerance $l_e$. The target simplex has radius $tx>D_0$.
\end{proof}

\subsection{A criterion for all designs}
The next test covers arbitrary tolerances, including zero, and allows $D_0<D_{2b}$. It eliminates the readings and any rank constraint. It also gives computable upper and lower bounds without sampling possible data.

Fix $1\le r\le p+1$ masks $D_1,\ldots,D_r$ with $|D_i|\le b$. On the scalar space of $z=(x_1,\ldots,x_r,y)$ define the linear forms
\[
        L_{ie}z=a_e x_i-y_e\quad(e\notin D_i),\qquad
        C_i z=t x_i .
\]
First restrict all forms to the subspace where $L_{ie}z=0$ for $l_e=0$. For a probability vector $\alpha$ of length $r$ define
\[
          H_\alpha=C^{\mathsf T}(\diag\alpha-\alpha\alpha^{\mathsf T})C .
\]
A nonnegative weight array $w$ on the remaining constrained pairs has cost $\sum w_{ie}l_e^2$.

\begin{thm}[Quadratic certificate for the scalar radius]\label{th:cert}
For the given masks and weights $\alpha$, put
\begin{equation}\label{cert}
 \mathcal E(\alpha;D_1,\ldots,D_r)
 =\min\left\{\sum w_{ie}l_e^2:
       w\ge0,\quad \sum w_{ie} L_{ie}^{\mathsf T}L_{ie}\succeq H_\alpha\right\}.
\end{equation}
Then $R_p^2$ is the supremum of $\mathcal E$ over the indicated masks and $\alpha$. In particular $R_p=D_{2b}$ if and only if each such comparison has a certificate of cost at most $D_{2b}^2$.

For any integer $s\ge2$ restrict to $r\le\min(s,p+1)$ and $\alpha_i$ integer multiples of $1/s$. The resulting maximum $E_s$ satisfies
\begin{equation}\label{quant}
                   (1-1/s)R_p^2\le E_s\le R_p^2 .
\end{equation}
It uses at most $2^{s-1}(\sum_{j=0}^b\binom mj)^s$ semidefinite programs for $b\le m$.
\end{thm}
\begin{proof}
Realize all vector unknowns by assigning a row vector to each scalar coordinate in $z$, and let $G$ be their Gram matrix in a basis of the restricted space. For fixed masks and $\alpha$ the maximum variance is the supremum of
\[
 \operatorname{tr}(H_\alpha G),\qquad
 G\succeq0,\quad L_{ie}G L_{ie}^{\mathsf T}\le l_e^2
\]
if the rank restriction can be removed. Indeed, factor any feasible $G$ in a Euclidean space and project all its row vectors onto the span of the target differences $C_i-C_1$ evaluated on this factor. The span has dimension at most $r-1\le p$. Projection preserves every target distance, respects zero restrictions and only decreases row errors. This proves the assertion. The objective is bounded by \eqref{jung}, and a sufficiently small positive multiple of the identity is strictly feasible with all remaining tolerances positive. Semidefinite duality with attainment gives \eqref{cert}, including the trivial zero-dimensional case. Now take the supremum over data and use Lemma~\ref{lem:ball}.

For the lower bound in \eqref{quant} sample $s$ entries of any such target list independently with law $\alpha$. The expected empirical variance is $(1-1/s)V_\alpha$. Some realization attains at least this value and has at most $p+1$ distinct entries. After omitting zero weights, the multiplicities form a composition of $s$. There are $2^{s-1}$ compositions and at most $(\sum_{j=0}^b\binom mj)^s$ ordered lists for each, allowing repeated masks even for distinct explanations.
\end{proof}

For rational coefficients the full test is also a finite decision procedure. Enumerate the masks, compute $D_{2b}$ by the scalar programs, and apply real quantifier elimination to the statement $\forall\alpha\,\exists w$ in \eqref{cert}, using principal minors for positive semidefiniteness. Bound \eqref{quant} avoids this step for relative accuracy. The count is polynomial in the row count at fixed $b,s$, independently of the vector dimension. It concerns the unconditional radius. Selecting the center of the feasible targets for particular vector readings is a separate optimization.

\subsection{Clock comparisons}
Take $a_e$ to be oriented incidence rows of a finite multigraph, and $t$ the difference between two distinct specified vertices. By summing along a path and using the shortest distance potential for the reverse bound, $d(F)$ is the shortest surviving length. If the vertices are disconnected, a componentwise constant potential gives infinite radius. The scalar formula is \cite[Theorem A]{E}. That paper asks when individual Euclidean ball errors preserve the scalar radius for one vector difference.

\begin{cor}[Vector clock criterion]\label{cor:clock}
For any finite scalar radius, equality holds precisely when for every list of at most $p+1$ masks and every probability vector $\alpha$ the following energy inequality admits nonnegative weights of cost at most $D_{2b}^2$:
\[
 \sum_i\alpha_i\left|t x_i-\sum_j\alpha_j t x_j\right|^2
 \le\sum_{i,e\notin D_i:\, l_e>0}w_{ie}|a_e x_i-y_e|^2
\]
for all scalar potentials and reports obeying the zero-tolerance equations. For positive lengths with $D_{2b}=D_0$ this is equivalent to the existence of $(p+1)b+1$ edge-disjoint shortest paths.
\end{cor}
\begin{proof}
The first assertion expands \eqref{cert}. For the second, orient each edge on a shortest path in order of increasing distance from the initial vertex. Positivity ensures a single orientation. Every directed path between the specified vertices in this subgraph has the original shortest length, by telescoping. Apply the unit-capacity max-flow min-cut theorem to \eqref{flat}.
\end{proof}

For example three separate unit-tolerance reports of one difference with $b=1$ give $R_1=1$ and $R_2=2/\sqrt3$. Indeed take the reports to be the edge midpoints of an equilateral triangle of side two. Each vertex lies within tolerance of two reports. The upper bound is \eqref{jung}. With four unit reports the vector radius remains one in dimension two. For three tolerances $1,1,100$, again with one possible fault, $D_2=100$ and every vector radius equals $100$. If the two unit reports are more than two apart every explanation respects the last report. Otherwise all feasible values lie within two of the midpoint of the unit reports. Here $D_3=\infty$, illustrating the role of $D_0=D_{2b}$ in the path criterion.

\section{A question}
For separate row tolerances, can the approximation \eqref{quant} be achieved by semidefinite programs of total formulation size polynomial in both $m$ and the reciprocal relative precision when there is just one fault, uniformly in the vector dimension?

\end{document}